\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\hypersetup{pdftitle={Norm attainment and similarity of square-zero operators},pdflang={en},pdfauthor={Daniel Kmita and Carlos Lizama},pdfkeywords={Norm-attaining operator, square-zero operator, nuclear perturbation, similarity, equivalent norm, resolvent}}
\begin{document}
\begin{center}
{\LARGE\bfseries Norm attainment and similarity of square-zero operators\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
Corresponding author: \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
Let $N$ be a prescribed noncompact square-zero operator on a real or complex reflexive Banach space $X$. Given $\varepsilon>0$, we construct an equivalent norm and an invertible operator $U$ such that both $U-I$ and $U^{-1}NU-N$ have nuclear norm below $\varepsilon$. Writing $M=U^{-1}NU$, every nontrivial unipotent $I+zN$ belongs to the interior of the norm-attaining operators in the full operator algebra, whereas no $I+zM$, $z\ne0$, attains its norm. The two nilpotents have the same kernel, range and Calkin class, and both have norm one without attaining it. The same contrast holds simultaneously for all nonzero resolvent parameters and for attainment of the optimal rank-one perturbation norm that creates a prescribed eigenvalue. We also obtain arbitrarily close equivalent norms with opposite behaviour for the same nilpotent, and a strictly convex example arbitrarily close to Hilbert space with common closed, norm-one complemented kernel and range. No separability assumption is required in the main theorem.
\end{abstract}

{\small\noindent\textbf{Acknowledgments.} Daniel Kmita was financed in part by the Coordena\c c\~ao de Aperfei\c coamento
de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001.
Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par}

\section{Introduction}
Norm attainment by a bounded operator depends on the norms of its domain and range. Similarity preserves the algebraic and spectral structure of an operator but need not preserve norm attainment. We study this distinction for square-zero operators and for all their nontrivial scalar perturbations of the identity simultaneously.

Shkarin \cite{Shkarin2009} related norm attainment by compact perturbations of the identity to the boundary of the pseudospectrum. His Proposition~1.10 constructs an equivalent norm on $\ell_2$ and a rank-one square-zero operator $R$ for which $I+R$ does not attain its norm. His Theorem~1.6 also gives norm-attainment results on $p$-spaces when a compact perturbation strictly increases the operator norm. The present construction concerns a prescribed noncompact square-zero operator on an arbitrary reflexive space. A single renorming produces two arbitrarily close, similar operators with opposite norm-attainment behaviour for every nonzero scalar parameter. On the attaining side the conclusion is stable under arbitrary sufficiently small operator perturbations.

Jung, Mart\'inez-Cervantes and Rueda Zoca \cite{Jung2024} provide a rank-one perturbation that increases the norm of an operator between reflexive spaces while the perturbed operator fails to attain its norm. Every infinite-dimensional reflexive space can serve as the domain. Our result keeps the endomorphism space fixed and imposes similarity, small nuclear conjugation and the simultaneous contrast for all scalar parameters.

Let $\mathbb K$ denote $\mathbb R$ or $\mathbb C$. For an equivalent norm $p$ on a Banach space $X$, write $\mathrm{NA}_p(X)$ for the set of operators in $\mathcal L(X)$ which attain their operator norm on the $p$-unit sphere. Its interior is always taken in the whole space $\mathcal L(X,p)$ with the operator norm, not in an algebraic subspace. The nuclear norm is
\[
 \|A\|_{\mathcal N,p}
 =\inf\left\{\sum_j p(y_j)\|g_j\|_{p,*}:
       Ax=\sum_jg_j(x)y_j\right\},
\]
where the infimum runs over all nuclear representations of $A$.

\begin{theorem}\label{np:main}
Let $X$ be a real or complex reflexive Banach space, and let $N\in\mathcal L(X)$ be noncompact with $N^2=0$. For every $\varepsilon>0$ there are an equivalent norm $p$ on $X$ and an invertible operator $U=I-V$ such that, for $M=U^{-1}NU$, the following hold:
\begin{enumerate}
\item $M^2=0$, $M$ is noncompact, and
\[
 \|N\|_p=\|M\|_p=1,
 \qquad N,M\notin\mathrm{NA}_p(X).
\]
\item For every $z\in\mathbb K\setminus\{0\}$,
\[
 I+zN\in\operatorname{int}\mathrm{NA}_p(X),
 \qquad I+zM\notin\mathrm{NA}_p(X).
\]
\item The perturbations satisfy
\[
 \|U-I\|_{\mathcal N,p}<\varepsilon,
 \qquad \|M-N\|_{\mathcal N,p}<\varepsilon.
\]
Moreover, $U$ fixes $\ker N$ pointwise, and
\[
 \ker M=\ker N,
 \qquad \operatorname{ran}M=\operatorname{ran}N.
\]
\item For every $z\ne0$, with
\[
 \phi(t)=\frac{t+\sqrt{t^2+4}}2\qquad(t\ge0),
\]
one has
\[
 \|I+zM\|_p=\phi(|z|)
 <\|I+zN\|_p<1+|z|.
\]
\end{enumerate}
No separability assumption is imposed on $X$.
\end{theorem}

The norm $p$ and the conjugating operator $U$ work for all parameters $z$ at once. The open neighbourhood certifying $I+zN\in\operatorname{int}\mathrm{NA}_p(X)$ may depend on $z$. The theorem does not assert that $p$ can be chosen arbitrarily close to the initially given norm on $X$.

The proof uses a sequence of two-dimensional coordinate maps which tend pointwise to zero. On each coordinate plane the norm of a shear is explicit. For $N$, some finite coordinate has a strict advantage over the limiting shear norm; finite-dimensional range and reflexivity then make norm attainment stable in the full operator algebra. A nuclear change of coordinates removes every such advantage for $M$ while leaving the limiting norm unchanged.

We first establish the coordinate construction and the two-dimensional calculation. Section~\ref{np:sec-proof} proves Theorem~\ref{np:main}. Section~\ref{np:sec-cor} gives consequences for generated algebras, nearby renormings and rank-one spectral perturbations. In Section~\ref{np:sec-hilbert} we give a strictly convex example whose norm is arbitrarily close to a Hilbert norm.

\section{Two-dimensional norms and coordinates}

For $(u,v)\in\mathbb K^2$, define
\[
 \gamma(u,v)=\frac{|u|+\sqrt{|u|^2+4|v|^2}}2,
 \qquad L(u,v)=|u|+|v|,
\]
and, for $0\le\theta\le1$, put
\[
 \gamma_\theta=(1-\theta)\gamma+\theta L,
 \qquad
 H_\theta(t)=(1-\theta)\phi(t)+\theta(1+t).
\]

\begin{lemma}\label{np:shear}
The functions $\gamma_\theta$ are norms. For the shear
$S_z(u,v)=(u+zv,v)$ one has
\begin{equation}\label{np:eq-shear}
 \|S_z\|_{\gamma_\theta}=H_\theta(|z|),
\end{equation}
and $(0,1)$ is a unit vector at which this norm is attained. Furthermore,
\begin{equation}\label{np:eq-phi}
 \frac12\le\phi'(t)<1\quad(t\ge0),
 \qquad 1+\frac t2<\phi(t)<1+t\quad(t>0).
\end{equation}
If $0<a<1$, $0\le\theta<1$, and $b=a(1-\theta)$, then
\begin{equation}\label{np:eq-damped}
 H_\theta(bt)<\phi(t)\qquad(t>0).
\end{equation}
\end{lemma}
\begin{proof}
The quantity $\gamma(u,v)$ is the operator norm on $\ell_2^2$ of
\[
 \begin{pmatrix}v&u\\0&v\end{pmatrix}.
\]
Indeed, the square of the largest singular value is
\[
 |v|^2+\frac{|u|^2}2
     +\frac{|u|}2\sqrt{|u|^2+4|v|^2}.
\]
Thus $\gamma$ is a norm, and
\[
 \max\{|u|,|v|\}\le\gamma(u,v)\le L(u,v)\le2\gamma(u,v).
\]
The same statements hold over both scalar fields. Multiplication of the displayed matrix by $\begin{pmatrix}1&z\\0&1\end{pmatrix}$ gives
$\gamma(S_zw)\le\phi(|z|)\gamma(w)$. Also,
$L(S_zw)\le L(w)+|z||v|$. With $t=|z|$, therefore,
\begin{align*}
 \gamma_\theta(S_zw)
 &\le\gamma_\theta(w)
      +(1-\theta)(\phi(t)-1)\gamma(w)+\theta t|v|\\
 &\le H_\theta(t)\gamma_\theta(w).
\end{align*}
Here $\gamma(w)\le\gamma_\theta(w)$ and $|v|\le\gamma_\theta(w)$. Evaluation at $(0,1)$ proves \eqref{np:eq-shear}. Direct differentiation proves \eqref{np:eq-phi}.

For $s\ge0$, $1+s-\phi(s)\le s/2$, so
$H_\theta(s)\le\phi(s)+\theta s/2$. The lower bound on $\phi'$ gives
\[
 H_\theta(bt)
 \le\phi(t)-\frac t2\big(1-b(1+\theta)\big)
 <\phi(t),
\]
because $b(1+\theta)=a(1-\theta^2)<1$.
\end{proof}

\begin{lemma}\label{np:coordinates}
Under the hypotheses of Theorem~\ref{np:main}, there exist unit vectors $u_n\in X$, vectors $v_n=Nu_n$, and a bounded weakly null sequence $(f_n)$ in $X^*$ such that
\begin{equation}\label{np:eq-biorthogonal}
 \inf_n\|v_n\|>0,
 \qquad f_n(u_m)=0,
 \qquad f_n(v_m)=\delta_{nm}
 \quad(n,m\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Noncompactness and reflexivity yield a unit weakly null sequence $(x_j)$ such that $\inf_j\|Nx_j\|>0$. To see this, choose a bounded sequence whose images have no norm-convergent subsequence, pass to a weakly convergent subsequence in $X$, subtract its weak limit, and retain a subsequence on which the image norms are bounded below. The resulting vectors have norms bounded above and bounded away from zero and can be normalized.

There is consequently a constant $c>0$ such that every closed subspace $Z\subset X$ of finite codimension contains a unit vector $u$ with $\|Nu\|\ge c$. In fact, choose a bounded projection onto a finite-dimensional complement of $Z$. It sends $x_j$ to zero in norm, so $x_j$ can be approximated in norm by vectors of $Z$. Normalize these approximants and use a fixed lower bound smaller than $\inf_j\|Nx_j\|$.

We construct $u_n,v_n$ and auxiliary functionals $g_n$ inductively. Let $F$ be the span of the previously chosen planes $[u_j,v_j]$. Take a finite set $D\subset B_{X^*}$ satisfying
\[
 \|y\|\le2\max_{h\in D}|h(y)|\qquad(y\in F).
\]
Choose a unit vector $u_n$ with $\|Nu_n\|\ge c$ in the common kernel of the members of $D$, of all previously chosen $g_j$, and of $h\circ N$ for every $h\in D\cup\{g_1,\ldots,g_{n-1}\}$. Set $v_n=Nu_n$. Both $u_n$ and $v_n$ are annihilated by every member of $D$ and by every preceding $g_j$.

For $w=s u_n+r v_n$ and $y\in F$, the finite norming set gives
$\|y\|\le2\|y+w\|$ and hence $\|w\|\le3\|y+w\|$. Since $Nw=s v_n$,
\[
 |s|\le\frac{\|N\|}{c}\|w\|,
 \qquad
 |r|\le\frac{1+\|N\|/c}{c}\|w\|.
\]
It follows that the linear functional $y+s u_n+r v_n\mapsto r$ is well defined and has norm bounded independently of $n$. Extend it by Hahn--Banach to $g_n\in X^*$. Then $(g_n)$ is bounded, $g_n(u_m)=0$ for every $m$, and $g_n(v_m)=\delta_{nm}$; the conditions for future indices follow from the inductive kernel restrictions.

Since $X^*$ is reflexive, $(g_n)$ has a weakly convergent subsequence, say $g_{n_j}\rightharpoonup g$. For each fixed $m$ all sufficiently late terms vanish on $u_m,v_m$, so $g$ annihilates every selected plane. Replace $g_{n_j}$ by $g_{n_j}-g$ and retain the corresponding $u_{n_j},v_{n_j}$. Reindexing gives \eqref{np:eq-biorthogonal} and weak convergence to zero. This argument uses only sequential compactness of bounded sets in reflexive spaces and is valid without separability.
\end{proof}

\begin{lemma}\label{np:finite-detection}
Let $E$ be reflexive with a norm of the form
\[
 p(x)=\max\left\{q_0(x),\ \sup_{n\ge1}q_n(x)\right\},
\]
where $q_0$ is a continuous seminorm and $q_n(x)=\|Q_nx\|_{F_n}$ for linear maps $Q_n$ into finite-dimensional normed spaces. For $T\in\mathcal L(E)$ write
\[
 c_n(T)=\sup_{p(x)\le1}q_n(Tx)\quad(n\ge0).
\]
If a finite set $A\subset\mathbb N$ satisfies
\[
 \max_{n\in A}c_n(T)>
       \max\left\{c_0(T),\sup_{n\notin A}c_n(T)\right\},
\]
then $T\in\operatorname{int}\mathrm{NA}_p(E)$.
\end{lemma}
\begin{proof}
Each $q_n$ is dominated by $p$. Consequently each $c_n$, including $c_0$, is $1$-Lipschitz in the operator norm. The strict gap persists for all sufficiently small perturbations $S$ of $T$, and then
$\|S\|_p=\max_{n\in A}c_n(S)$. Choose an index realizing this finite maximum. The operator $Q_nS$ attains its norm because it has finite-dimensional range and its domain is reflexive. A unit vector realizing that norm also realizes $\|S\|_p$.
\end{proof}

\section{The simultaneous renorming and similarity}\label{np:sec-proof}

Fix the sequences from Lemma~\ref{np:coordinates}. Set
\[
 s_n=2^{-n},\qquad a_n=1-s_n^2,
 \qquad b(x)=\|x\|+4\|Nx\|.
\]
Thus $a_n\ge3/4$ and $\|N\|_b\le1/4$. Define
\[
 \pi_nx=(a_nf_n(x),f_n(Nx)),
 \qquad
 j_n(u,v)=a_n^{-1}u v_n+v u_n.
\]
Biorthogonality gives
\begin{equation}\label{np:eq-coordinates}
 \pi_nj_n=I_{\mathbb K^2},\qquad
 \pi_mj_n=0\ (m\ne n),\qquad
 \pi_n(I+zN)=S_{za_n}\pi_n.
\end{equation}
The maps $j_n$ are uniformly bounded from $(\mathbb K^2,\gamma)$ into $(X,b)$. Choose $\alpha>0$ so small that
\begin{equation}\label{np:eq-alpha}
 \alpha b(j_nw)\le\gamma(w)\qquad(n\ge1,\ w\in\mathbb K^2).
\end{equation}
For $0\le d\le1$, put
\begin{equation}\label{np:eq-renorm}
 p_d(x)=\max\left\{\alpha b(x),\
             \sup_{n\ge1}\gamma_{ds_n}(\pi_nx)\right\}.
\end{equation}

\begin{proposition}\label{np:norms}
The norms $p_d$ are equivalent to the initial norm with equivalence constants independent of $d\in[0,1]$. They satisfy
\begin{equation}\label{np:eq-nearby}
 p_0(x)\le p_d(x)\le(1+d)p_0(x).
\end{equation}
For $\theta_n=ds_n$, the map $j_n$ is an isometry from $(\mathbb K^2,\gamma_{\theta_n})$ into $(X,p_d)$, and
\begin{equation}\label{np:eq-exact-coordinates}
 p_d(u_n)=1,\qquad p_d(v_n)=a_n,
 \qquad \|f_n\circ N\|_{p_d,*}=1.
\end{equation}
For every fixed $x\in X$, $\pi_nx\to0$. Finally,
$\|N\|_{p_d}=1$ and $N$ does not attain its norm for any $d\in[0,1]$.
\end{proposition}
\begin{proof}
The lower bound $p_d(x)\ge\alpha\|x\|$ is immediate. Uniform boundedness of $(f_n)$ and of $(a_n)$, together with $\gamma_\theta\le L$, gives a uniform upper bound by a constant times $\|x\|$. The inequalities $\gamma\le\gamma_\theta\le(1+\theta)\gamma$ give \eqref{np:eq-nearby}.

Equations \eqref{np:eq-coordinates} and \eqref{np:eq-alpha} imply
$p_d(j_nw)=\gamma_{\theta_n}(w)$. This gives the first two identities in \eqref{np:eq-exact-coordinates}. Since
$|f_n(Nx)|\le\gamma_{\theta_n}(\pi_nx)\le p_d(x)$ and $f_n(Nu_n)=1$, the dual norm is also exactly one. Weak nullity of $(f_n)$ gives pointwise convergence $\pi_nx\to0$.

For the coordinate part of $p_d(Nx)$,
\[
 \gamma_{\theta_n}(\pi_nNx)=a_n|f_n(Nx)|\le a_np_d(x).
\]
The other part satisfies $\alpha b(Nx)\le p_d(x)/4$. Thus $\|N\|_{p_d}\le1$, while testing at $u_n$ gives the reverse inequality because $a_n\to1$. If $x\ne0$, every coordinate is strictly smaller than $p_d(x)$ and the coordinate sequence tends to zero. Its positive supremum, if any, is attained at a finite index. Together with the estimate for $b$, this proves $p_d(Nx)<p_d(x)$.
\end{proof}

\begin{proposition}\label{np:attaining-shears}
If $d>0$, then for $z\ne0$ and $t=|z|$,
\begin{equation}\label{np:eq-Nnorm}
 \|I+zN\|_{p_d}
   =\max_{n\ge1}H_{ds_n}(a_nt)
   >\phi(t),
\end{equation}
and $I+zN\in\operatorname{int}\mathrm{NA}_{p_d}(X)$. In addition,
$\|I+zN\|_{p_d}<1+t$.
For $d=0$, one instead has
\begin{equation}\label{np:eq-Nzero}
 \|I+zN\|_{p_0}=\phi(t),
 \qquad I+zN\notin\mathrm{NA}_{p_0}(X).
\end{equation}
\end{proposition}
\begin{proof}
The map $\pi_n$ is contractive from $(X,p_d)$ to $(\mathbb K^2,\gamma_{ds_n})$ and has the isometric right inverse $j_n$. Therefore \eqref{np:eq-coordinates} and Lemma~\ref{np:shear} imply
\[
 \|\pi_n(I+zN)\|_{p_d\to\gamma_{ds_n}}
    =H_{ds_n}(a_nt).
\]
The base seminorm has operator bound
\[
 \sup_{p_d(x)\le1}\alpha b((I+zN)x)
       \le1+t/4.
\]
Now $H_{ds_n}(a_nt)\to\phi(t)$. When $d>0$, the derivative bound on $\phi$ yields
\begin{align*}
 H_{ds_n}(a_nt)-\phi(t)
 &\ge -ts_n^2+ds_n\big(1+a_nt-\phi(a_nt)\big).
\end{align*}
The factor in parentheses converges to the strictly positive number $1+t-\phi(t)$. Thus all sufficiently late terms exceed their limit. The supremum of the sequence is attained at a finite index and is strictly greater than $\phi(t)>1+t/4$. This proves \eqref{np:eq-Nnorm}. Taking the finite set of indices above the midpoint between this maximum and $\phi(t)$ and applying Lemma~\ref{np:finite-detection} proves the interior assertion. At an index attaining the maximum,
$H_{ds_n}(a_nt)\le1+a_nt<1+t$.

When $d=0$, the coordinate norms are $\phi(a_nt)<\phi(t)$ and tend to $\phi(t)$. Hence the full operator norm is $\phi(t)$. For any fixed nonzero $x$, the coordinate values of $(I+zN)x$ tend to zero; each is strictly smaller than $\phi(t)p_0(x)$. The base value is bounded by $(1+t/4)p_0(x)$. Their maximum is therefore strictly smaller than $\phi(t)p_0(x)$, proving \eqref{np:eq-Nzero}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{np:main}]
For $d>0$ define
\begin{equation}\label{np:eq-V}
 V_dx=\sum_{n\ge1}ds_n f_n(Nx)u_n.
\end{equation}
By \eqref{np:eq-exact-coordinates}, this is a nuclear representation in $(X,p_d)$ and
\begin{equation}\label{np:eq-nuclear}
 \|V_d\|_{\mathcal N,p_d}\le\sum_n ds_n=d,
 \qquad
 \|NV_d\|_{\mathcal N,p_d}
     \le d\sum_n s_na_n<d.
\end{equation}
In the norm $b$, the norms of $u_n$ and of $f_n\circ N$ are uniformly bounded, independently of $d$. Thus $\|V_d\|_b\le C d$ for a constant $C$ independent of $d$.

Choose
\[
 0<d<\min\{1,\varepsilon\}
 \quad\hbox{so small that}\quad \|V_d\|_b<1.
\]
Write $V=V_d$, $p=p_d$, $U=I-V$, and set $M=N(I-V)$. Since $\|V\|_p\le d<1$, $U$ is invertible. As $VN=0$, one has $U^{-1}N=N$, and consequently
\[
 M=U^{-1}NU,
 \qquad M^2=0,
 \qquad \|M\|_b
       \le\tfrac14(1+\|V\|_b)<\tfrac12.
\]
The nuclear estimates in the theorem follow from \eqref{np:eq-nuclear}. In particular, $M-N$ is compact, so $M$ is noncompact. The operator $U$ fixes $\ker N$ pointwise. Its inverse does the same, which proves $\ker M=\ker N$. Since $U$ is onto, $M=NU$ also gives $\operatorname{ran}M=\operatorname{ran}N$.

Put $\theta_n=ds_n$ and $b_n=a_n(1-\theta_n)$. Biorthogonality gives
\[
 Vu_n=\theta_nu_n,\quad Vv_n=0,\quad
 f_n(Mx)=(1-\theta_n)f_n(Nx),\quad NM=0.
\]
Therefore
\[
 \pi_n(I+zM)=S_{zb_n}\pi_n,
 \qquad Mj_n(u,v)=j_n(b_nv,0).
\]
Each plane is invariant, and the coordinate operator norm of $I+zM$ equals $H_{\theta_n}(b_n|z|)$. For $t=|z|>0$, Lemma~\ref{np:shear} yields
\[
 H_{\theta_n}(b_nt)<\phi(t),
 \qquad H_{\theta_n}(b_nt)\longrightarrow\phi(t).
\]
The base seminorm contributes at most $1+t\|M\|_b<1+t/2<\phi(t)$. It follows that $\|I+zM\|_p=\phi(t)$. As before, for a fixed vector all coordinate values tend to zero and every one is strictly below the operator norm times the vector norm. The base value is also strictly below it. Thus $I+zM$ does not attain its norm.

For $M$ itself, the coordinate bounds are $b_n<1$ and $b_n\to1$, and the base bound is $\|M\|_b<1/2$. Testing at $u_n$ proves $\|M\|_p=1$, and the same pointwise argument proves non-attainment. Proposition~\ref{np:norms} handles $N$, and Proposition~\ref{np:attaining-shears} supplies all remaining assertions.
\end{proof}

\section{Consequences}\label{np:sec-cor}

\subsection{Generated algebras, groups and nearby norms}

\begin{corollary}\label{np:algebras}
For the norm and operators of Theorem~\ref{np:main}, the two algebras
\[
 \mathcal A_N=\{aI+bN:a,b\in\mathbb K\},
 \qquad
 \mathcal A_M=\{aI+bM:a,b\in\mathbb K\}
\]
are conjugate and have identical images in the Calkin algebra. Every invertible element of $\mathcal A_N$ attains its norm; if it is not a scalar multiple of $I$, it belongs to $\operatorname{int}\mathrm{NA}_p(X)$. The only norm-attaining elements of $\mathcal A_M$ are the scalar multiples of $I$.
\end{corollary}
\begin{proof}
An element $aI+bN$ is invertible exactly when $a\ne0$, and then its inverse is $a^{-1}I-ba^{-2}N$. The analogous statement holds for $M$. Apply Theorem~\ref{np:main} after scalar multiplication, including its non-attainment assertion for $N$ and $M$ themselves. Conjugacy follows from $M=U^{-1}NU$, and $M-N$ is nuclear and hence compact.
\end{proof}

In particular, the norm-continuous groups $e^{tN}=I+tN$ and $e^{tM}=I+tM$ are similar. Every nonidentity member of the first lies in the interior of the norm-attaining operators, whereas every nonidentity member of the second fails to attain its norm. The identity is a boundary point of $\mathrm{NA}_p(X)$, since $I+tM\to I$ in operator norm as $t\to0$.

\begin{corollary}\label{np:close-norms}
For a prescribed $N$ as in Theorem~\ref{np:main}, there exists an equivalent norm $p_0$ such that for every $\eta>0$ there is an equivalent norm $p$ satisfying
\[
 p_0\le p\le(1+\eta)p_0,
\]
for which
\[
 I+zN\notin\mathrm{NA}_{p_0}(X),
 \qquad I+zN\in\operatorname{int}\mathrm{NA}_p(X)
 \quad(z\ne0).
\]
In both norms $N$ has norm one and fails to attain it.
\end{corollary}
\begin{proof}
Use $p_0$ from \eqref{np:eq-renorm} and choose $0<d\le\min\{1,\eta\}$. The assertion follows from Propositions~\ref{np:norms} and \ref{np:attaining-shears}.
\end{proof}

These assertions preserve additional algebraic features of a prescribed operator. For example, closedness of the range and noncomplementability of the kernel are preserved because the kernel and range are unchanged as sets. For a concrete instance with noncomplemented kernel one may take $N=jq$ in the Kalton--Peck exact sequence
\[
 0\longrightarrow\ell_2\xrightarrow{j}Z_2
       \xrightarrow{q}\ell_2\longrightarrow0
\]
\cite{KaltonPeck1979}. Since $qj=0$ and the sequence does not split, $N^2=0$ and
$\operatorname{ran}N=\ker N=j(\ell_2)$ is closed and noncomplemented. The operator $N$ is noncompact: it maps bounded lifts under the quotient $q$ of the standard basis of $\ell_2$ to the separated sequence $j(e_n)$. Theorem~\ref{np:main} therefore applies while retaining precisely this kernel and range.

\subsection{Resolvents and rank-one spectral perturbations}

For a complex Banach space, let $\sigma_p(A)$ denote the point spectrum. The following elementary observation records the relevant boundary question using rank-one perturbations. Its norm-attaining implication is the standard rank-one construction used, for example, in \cite[Lemma~2.1]{Shkarin2009}.

\begin{proposition}\label{np:threshold}
Let $A\in\mathcal L(X)$ and $\lambda\notin\sigma(A)$. Then
\begin{equation}\label{np:eq-threshold}
 \inf\{\|R\|:\operatorname{rank}R=1,
               \ \lambda\in\sigma_p(A+R)\}
       =\| (\lambda I-A)^{-1}\|^{-1}.
\end{equation}
The infimum is attained if and only if $(\lambda I-A)^{-1}$ attains its norm. The same assertions hold over the real field whenever $\lambda\in\mathbb R$ and $\lambda I-A$ is invertible.
\end{proposition}
\begin{proof}
Set $B=\lambda I-A$ and $d=\|B^{-1}\|^{-1}>0$. If $(A+R)x=\lambda x$ with $\|x\|=1$, then
\[
 d\le\|Bx\|=\|Rx\|\le\|R\|.
\]
Conversely, for every unit vector $x$ choose $f\in X^*$ with $\|f\|=f(x)=1$ and put $Ry=f(y)Bx$. This is a rank-one operator, $\lambda\in\sigma_p(A+R)$ and $\|R\|=\|Bx\|$. Taking infima proves \eqref{np:eq-threshold}, because $\inf_{\|x\|=1}\|Bx\|=d$.

If $\|R\|=d$ at an eigenvector $x$, the displayed inequalities are equalities. The unit vector $y=Bx/d$ then satisfies $\|B^{-1}y\|=1/d$, so the inverse attains its norm. Conversely, a unit vector maximizing $B^{-1}$ gives a unit vector $x$ minimizing $B$; the rank-one construction just given then has norm $d$.
\end{proof}

\begin{corollary}\label{np:resolvents}
For the operators of Theorem~\ref{np:main}, all resolvents of $N$ at nonzero parameters attain their norm, and none of the corresponding resolvents of $M$ do. In the complex case,
\[
 \sigma(N)=\sigma(M)=\{0\},
\]
and, for every $\lambda\ne0$,
\begin{align*}
 \|(\lambda I-M)^{-1}\|_p
  &=\frac1{|\lambda|}\phi\left(\frac1{|\lambda|}\right),\\
 \|(\lambda I-N)^{-1}\|_p
  &>\frac1{|\lambda|}\phi\left(\frac1{|\lambda|}\right).
\end{align*}
For each such $\lambda$, the infimum in \eqref{np:eq-threshold} is attained for $A=N$ and is not attained for $A=M$. The same conclusion holds for all real nonzero $\lambda$ in the real case.
\end{corollary}
\begin{proof}
For $A=N,M$, square-zero nilpotence gives
\[
 (\lambda I-A)^{-1}=\lambda^{-1}(I+\lambda^{-1}A).
\]
The assertions follow from Theorem~\ref{np:main} and Proposition~\ref{np:threshold}. Both operators are nonzero nilpotents, so their complex spectra are exactly $\{0\}$.
\end{proof}

This corollary concerns attainment of the optimal \emph{rank-one} perturbation norm. It does not assert failure of a closed-pseudospectrum formula involving all bounded perturbations.

\section{A strictly convex example close to Hilbert space}\label{np:sec-hilbert}

The preceding renorming is defined using a maximum and need not be strictly convex. The next construction shows that strict convexity is compatible with the same contrast, even at arbitrarily small multiplicative distance from a Hilbert norm.

\begin{theorem}\label{np:hilbert-example}
Given $\varepsilon,\delta>0$, there is a strictly convex norm $p$ on the vector space $\ell_2(\mathbb N;\mathbb K^2)$ with
\[
 \|x\|_2\le p(x)\le(1+\delta)\|x\|_2,
\]
and noncompact square-zero operators $N,M$ satisfying all the conclusions of Theorem~\ref{np:main}. Their common kernel equals their common range and is $1$-complemented in $(\ell_2(\mathbb N;\mathbb K^2),p)$.
\end{theorem}

We use the following norm-gap fact. It is a special case of \cite[Theorem~1.6]{Shkarin2009}; a short proof is included for the present setting. Write
$\|T\|_{\mathrm e}=\inf_{K\in\mathcal K(W)}\|T-K\|$.

\begin{lemma}\label{np:gap}
Let $W=(\bigoplus_{n\ge1}F_n)_{\ell_2}$, where each $F_n$ is finite-dimensional. If $\|T\|>\|T\|_{\mathrm e}$, then $T\in\operatorname{int}\mathrm{NA}(W)$.
\end{lemma}
\begin{proof}
For $x\in W$ and a bounded weakly null sequence $(y_j)$,
\[
 \|x+y_j\|^2-\|y_j\|^2\longrightarrow\|x\|^2.
\]
Indeed, truncate $x$ to finitely many coordinates, on which $y_j\to0$ in norm; the squared norm is additive across that finite set and its complement. The truncation error tends to zero uniformly in $j$ by boundedness.

Set $m=\|T\|$, $e=\|T\|_{\mathrm e}$, and take a unit maximizing sequence $x_j\rightharpoonup x$. Pass to a subsequence so that the needed norms converge. For $y_j=x_j-x$, the splitting identity and compactness give
\[
 1=\|x\|^2+\lim_j\|y_j\|^2,
 \qquad
 m^2=\|Tx\|^2+\lim_j\|Ty_j\|^2.
\]
For any compact $K$, $Ky_j\to0$, and hence
$\lim_j\|Ty_j\|\le e\lim_j\|y_j\|$. Therefore
\[
 m^2\le m^2\|x\|^2+e^2(1-\|x\|^2).
\]
As $m>e$, $\|x\|=1$ and $\|Tx\|=m$. Finally, both the operator norm and the essential norm are $1$-Lipschitz, so the strict gap persists on an open neighbourhood of $T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{np:hilbert-example}]
Choose $0<\eta<\min\{1,\varepsilon\}$ so small that $2^{\eta/4}\le1+\delta$, and put
\[
 \beta_n=\eta2^{-n},\qquad p_n=\frac2{1+\beta_n},
 \qquad W=\left(\bigoplus_{n\ge1}\ell_{p_n}^2\right)_{\ell_2}.
\]
Its norm, denoted $p$, satisfies
\[
 \|x\|_2\le p(x)\le2^{\eta/4}\|x\|_2.
\]
Indeed, $\|w\|_2\le\|w\|_{p_n}\le2^{\beta_n/2}\|w\|_2$ and $\beta_n\le\eta/2$. Since every $p_n>1$, each summand is strictly convex, and so is their $\ell_2$ sum. The space is reflexive.

For $t>0$, write $m_n(t)=\|S_t\|_{\ell_{p_n}^2}$. We claim that
\begin{equation}\label{np:eq-planar-strict}
 m_n(t)>\phi(t).
\end{equation}
Let $r=\phi(t)>1$, so $t=r-r^{-1}$ and $S_t(1,r)=r(r,1)$. The norm quotient at $(1,r)$ equals $r$. If this were a maximum, differentiating the norm quotient on the positive quadrant would make
\[
 S_t^{\mathsf T}(r^{p_n-1},1)
       \quad\hbox{proportional to}\quad(1,r^{p_n-1}).
\]
It would follow that $t=r^{p_n-1}-r^{1-p_n}$. Since $s\mapsto r^s-r^{-s}$ is strictly increasing, this identity and $t=r-r^{-1}$ would force $p_n=2$, a contradiction. Thus \eqref{np:eq-planar-strict} holds, over the complex field as well because the real positive vectors already give the strict inequality.

By continuity and compactness, choose $1-1/(n+1)<a_n<1$ such that
\[
 m_n(a_nt)>\phi(t)\qquad(1/n\le t\le n).
\]
The norms of the planes converge uniformly to the Euclidean norm on bounded sets; since $a_n\to1$,
$m_n(a_nt)\to\phi(t)$ for every fixed $t>0$.

Define $N$ on block $n$ by $N(u,v)=(a_nv,0)$. Block-diagonal operators on an $\ell_2$ sum have norm equal to the supremum of their block norms. Their norm is attained, when it is positive, exactly when a block attains the supremum: this follows by summing the squared block inequalities. Consequently $\|N\|=1$ without attainment, whereas
\[
 \|I+zN\|=\max_nm_n(a_n|z|)>\phi(|z|)
       \qquad(z\ne0).
\]
The maximum is finite-index. Phase multiplication on a coordinate is an isometry, so the formula is valid for every complex $z$.

Put $b_n=a_n(1-\beta_n)$ and define $M(u,v)=(b_nv,0)$ on block $n$. The Riesz--Thorin interpolation inequality \cite{BerghLofstrom1976}, with
$1/p_n=(1-\beta_n)/2+\beta_n$, gives
\[
 m_n(s)\le\phi(s)^{1-\beta_n}(1+s)^{\beta_n}
       \le H_{\beta_n}(s).
\]
For real scalars the same estimate follows because $S_s$ has nonnegative entries: its real and complex $\ell_{p_n}^2$ norms coincide. Lemma~\ref{np:shear} yields $m_n(b_nt)<\phi(t)$ for every $n$ and $t>0$, while these values tend to $\phi(t)$. It follows that $\|M\|=1$ and neither $M$ nor any $I+zM$, $z\ne0$, attains its norm. The exact norm is again $\|I+zM\|=\phi(|z|)$.

For a block-diagonal operator $T=(T_n)$ on $W$,
\[
 \|T\|_{\mathrm e}=\limsup_n\|T_n\|.
\]
The upper bound follows by subtracting finitely many blocks. For the lower bound, use unit vectors in distinct blocks nearly realizing their block norms. They are weakly null, so every compact operator sends them to zero in norm. Hence $\|I+zN\|_{\mathrm e}=\phi(|z|)$, and Lemma~\ref{np:gap} proves the interior assertion.

Define $U(u,v)=(u,(1-\beta_n)v)$ on block $n$. Then $U$ is invertible and $M=U^{-1}NU$. Each coordinate functional and each coordinate vector has norm one, so
\[
 \|U-I\|_{\mathcal N,p}\le\sum_n\beta_n=\eta<\varepsilon,
 \qquad
 \|M-N\|_{\mathcal N,p}\le\sum_na_n\beta_n<\eta.
\]
Both $a_n$ and $b_n$ are bounded away from zero. The common kernel and range are therefore the first-coordinate subspace, which is the range of a norm-one coordinate projection. Noncompactness follows by testing the second-coordinate unit vectors. Finally, at an index attaining $\|I+zN\|$ one has
$m_n(a_n|z|)\le1+a_n|z|<1+|z|$, completing all the assertions.
\end{proof}

\section{Scope of the construction}
The main theorem requires a noncompact square-zero operator to be given. It provides no general method for producing such an operator on an arbitrary reflexive space. Its conclusion concerns two-dimensional unital algebras and their scalar perturbations, not norm attainment by every operator on a space.

The construction shows that the similarity class, the exact kernel and range, and the Calkin class of a square-zero operator can all remain fixed while the norm-attainment behaviour of all nontrivial unipotent operators changes. The mechanism is the presence or absence of a strict maximum above a common limiting two-dimensional norm. The strict maximum also explains why norm attainment on one side remains valid under perturbations in the full operator algebra.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{BerghLofstrom1976}
J.~Bergh and J.~L\"ofstr\"om,
\emph{Interpolation Spaces: An Introduction},
Grundlehren der mathematischen Wissenschaften, vol.~223,
Springer-Verlag, Berlin--New York, 1976.
\doi{10.1007/978-3-642-66451-9}.
\bibitem{Jung2024}
M.~Jung, G.~Mart\'inez-Cervantes and A.~Rueda Zoca,
\emph{Rank-one perturbations and norm-attaining operators},
Math. Z. \textbf{306} (2024), article~62.
\doi{10.1007/s00209-024-03458-z}.
\bibitem{KaltonPeck1979}
N.~J.~Kalton and N.~T.~Peck,
\emph{Twisted sums of sequence spaces and the three space problem},
Trans. Amer. Math. Soc. \textbf{255} (1979), 1--30.
\doi{10.1090/S0002-9947-1979-0542869-X}.
\bibitem{Shkarin2009}
S.~Shkarin, \emph{Norm attaining operators and pseudospectrum},
Integral Equations Operator Theory \textbf{64} (2009), 115--136.
\doi{10.1007/s00020-009-1676-z}.
\end{thebibliography}
\end{document}